\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{000000}
\definecolor{pine}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={The first query saving in envy-free cake cutting},
 pdfauthor={Mack Grenfell},pdfsubject={Interval queries and certificates on common valuations},
 linkcolor=pine,citecolor=pine,urlcolor=pine}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{pine}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cost}{Q_n(\eps)}
\definecolor{light}{HTML}{C1C1C1}
\definecolor{pale}{HTML}{EFEFEF}
\newcommand{\share}[3]{\colorbox{#1}{\makebox[#2\linewidth]{\rule[-5pt]{0pt}{18pt}\small\bfseries #3}}}
\begin{document}
\color{ink}
\thispagestyle{plain}
\begingroup
\setlength{\parindent}{0pt}
\renewcommand{\sfdefault}{lmss}
{\fontsize{23}{27}\selectfont\bfseries\color[HTML]{000000} The first query saving in\\ envy-free cake cutting\par}
\vspace{5pt}
{\color[HTML]{242424}\large Sharp tolerances and the cost of certifying a division\par}
\vspace{6pt}
{\rmfamily\color[HTML]{000000}Mack Grenfell\hfill{\color[HTML]{494949}\small 16 December 2026}\par}
\endgroup\vspace{15pt}
\noindent
\begingroup\small\color[HTML]{000000}\textbf{Abstract.}
A deterministic protocol must terminate and bound additive envy by
$\eps$ on every profile and every legal sequence of cut replies.
We charge individual queries on runs where all $n\ge3$ valuations
coincide. The optimal worst cost first drops at $\eps=1/(3n-2)$,
from $n(n-1)$ to $n(n-1)-(n-2)$. We determine a linear number of
successive drops and the full cost curve for three agents. Requiring
equal shares on every common run delays the first saving to $1/n$. These lower
bounds allow one real integral of a bounded
Borel function against one agent's measure per query.
For a prescribed equal-length division into finite unions of intervals
we count interval queries only. For one agent on uniform input, a maximum cycle decomposition of
the changes of owner gives the cost of certifying all $n$ shares equal.
Deciding whether $K$ queries suffice is NP-complete.\par\endgroup

\section{The price of the first saving}
Suppose two rivals receive pieces of value $2t$ each, while the
agent checking their shares receives $3t$. Learning just the sum
$4t$ leaves open the possibility that one rival takes all $4t$.
The envy is still at most $t$. If each remaining share has value
$3t$, even the smaller holders tolerate this gap when they check
every piece. Normalization gives $(3n-2)t=1$.

Let $\cost$ be the least cost among deterministic interval protocols
correct on \emph{all} profiles. Cost is the supremum over all common
valuations and all legal replies. The same formulas hold if we charge
only runs on the uniform profile. Put $t_s=1/(3n-2s)$.

\begin{theorem}\label{th:first}
For $n\ge3$ and $1\le s\le\lfloor(3n+5)/13\rfloor$,
\[
 \cost=\begin{cases}
 n(n-1) & 0\le\eps<t_1,\\[2pt]
 n(n-1)-s(n-2s) & t_s\le\eps<t_{s+1}.
 \end{cases}
\]
At $t_1$, every common run costing less than $n(n-1)$ gives two
pieces of value $2t_1$ and the rest value $3t_1$.
\end{theorem}
\noindent
For three agents the cost drops from six to five at $1/7$. For
$n\ge7$ the second drop occurs at $1/(3n-4)$. We do not charge the
cost of the fallback on heterogeneous profiles.

\bigskip
\begingroup\small
\noindent\textbf{\color{pine}Five agents at the threshold.}\quad
The two smaller shares can be checked together.\\[5pt]
\setlength{\fboxsep}{0pt}
\noindent\share{light}{.15}{$2/13$}\hfill\share{light}{.15}{$2/13$}\hfill
\share{pale}{.225}{$3/13$}\hfill\share{pale}{.225}{$3/13$}\hfill\share{pale}{.225}{$3/13$}\par
\medskip\noindent
Each smaller holder needs four answers. Each larger holder needs three.
Together they use $2\cdot4+3\cdot3=17$ queries, down from twenty.
\par\endgroup

\newpage
\section{A constraint from two opposite changes}
Take $n\ge2$ and $\eps\ge0$. A valuation is a nonatomic Borel probability measure on
$[0,1]$. A complete allocation is a Borel partition
$A_1,\ldots,A_n$. Agent $i$ with valuation $v_i$ requires
\[
 v_i(A_j)-v_i(A_i)\le\eps\qquad(1\le j\le n).
\]
The next query, stopping rule and output are deterministic functions
of the public history. Every legal run must terminate and satisfy these
inequalities. An evaluation returns $v_i([a,b])$. A cut from $a$ with
target $s\in[0,v_i([a,1])]$ returns any $b\in[a,1]$ with $v_i([a,b])=s$.
The protocol must choose feasible targets. It can use any endpoints in the cake.

On a fixed run each reply records the integral of an interval
indicator, using the returned endpoint for a cut. Preserving those
integrals preserves the run \cite[Lemma~9]{coacci}. Inductively the
same question is asked and the recorded endpoint remains a legal
answer. The lower bounds through Section~\ref{sec:larger} also allow
a query returning $\int h\,dv_i$ for any bounded real Borel function
$h$ chosen by the protocol from the history.

Fix a common valuation $\mu$. Write $p_j=\mu(A_j)$ and let $m_i$
count queries to $i$. Then $\max p_j-\min p_j\le\eps$. First suppose
every $p_j>0$.
\begin{lemma}\label{lem:pair}
For any set $S$ of at least $m_i+2$ labels, there are distinct
$j,k\in S$ with
\[
                  p_j+p_k\le p_i+\eps.                 \tag{1}
\]
One of the two labels may be $i$.
\end{lemma}
\begin{proof}
Let $h_r$ be the recorded functions for agent $i$. Find a nonzero
vector $b$ supported on $S$ satisfying
\[
 \sum_\ell p_\ell b_\ell=0,\qquad
 \sum_\ell b_\ell\int_{A_\ell}h_r\,d\mu=0
                  \quad(1\le r\le m_i).
\]
There are more unknowns than equations. Write $a=b_j=\max b_\ell>0$
and $-c=b_k=\min b_\ell<0$. Change only agent $i$. On $A_\ell$
use the densities $1+b_\ell/c$ and $1-b_\ell/a$ relative to $\mu$
in separate runs.
Both are nonnegative, normalized and consistent with every reply.
Comparing to $j$ in the first and $k$ in the second gives
\begin{align*}
 (a+c)p_j &\le (c+b_i)p_i+c\eps,\\
 (a+c)p_k &\le (a-b_i)p_i+a\eps.
\end{align*}
If a comparison is with $i$ itself it holds automatically. Adding
eliminates the unknown change of the agent's own value.
\end{proof}

\paragraph{The feasible mass vectors.}
Keep agent $i$'s conditional measure on each piece fixed and vary the
masses $z_\ell$. The resulting polytope $P_i$ is given by
\[
 z\ge0,\quad \sum_\ell z_\ell=1,\qquad
 \sum_\ell \frac{z_\ell}{p_\ell}\int_{A_\ell} h_r\,d\mu
      = \int h_r\,d\mu\quad(1\le r\le m_i).
\]
If any pieces are null, omit their terms and fix their masses at zero.
The polytope contains $p$. Replay gives $z_j\le z_i+\eps$ throughout
$P_i$. At each vertex at most $m_i+1$ coordinates are positive,
since dependent columns on the support permit a two-sided change.

\newpage
\section{How many answers can one agent save?}
Order the labels so $p_1\le\cdots\le p_n$. For $\eps<t_{s+1}$ in
Theorem~\ref{th:first}, $3n-2s-2\ge2n-1$, so
$p_1\ge(1-(n-1)\eps)/n>\eps$. If $m_i\le n-2$, Lemma~\ref{lem:pair}
gives
\[
 p_1+p_2\le p_i+\eps\le p_n+\eps\le p_1+2\eps.
\]
Thus $p_2\le2\eps$ and $p_n\le3\eps$. Neither of the two smallest
holders can save, since that would give $p_1\le\eps$.
Summing the caps gives $1\le(3n-2)\eps$, with equality only for the
values in Theorem~\ref{th:first}. This proves the first lower bound
and rigidity.

For the later drops we need to count how many pieces can disappear
at a vertex of $P_i$. From now on suppose a saving occurs. Measure
masses in units of $\eps$ and write
\[
 x=p_1/\eps,\quad T=1/\eps,\quad H=\{\ell:p_\ell\le2\eps\},
 \quad h=|H|,\quad k=\max_i(n-1-m_i).
\]

\begin{lemma}\label{lem:savings}
For $k\ge1$ we have
\[
 T\le(n-h)(x+1)+\min\{2h,(h-k)(x+2)\}\le3n-2k.
\]
If $h<2k$, then $T\le 3n-2k-(2n-k)(2k-h)/k$.
\end{lemma}
\begin{proof}
Take $i$ saving $k$ queries. Each vertex $z$ of $P_i$ has at least
$k$ zeros. For any such zero $u$, take $b_\ell=z_\ell/p_\ell-1$.
This nonzero vector satisfies the equations in Lemma~\ref{lem:pair}
and $u$ is a minimizer. Pairing it with any maximizer $j$ there gives
$p_u+p_j\le p_i+\eps\le p_1+2\eps$. Thus every zero lies in $H$.

At each vertex at most $h-k$ entries in $H$ are positive, each
at most $z_i+\eps$. The resulting linear inequality
$z(H)\le(h-k)(z_i+\eps)$ holds on the whole polytope, in particular
at $p$. Consequently
\[
 hx\le p(H)/\eps\le\min\{2h,(h-k)(x+2)\}.
\]
Each remaining entry is at most $x+1$ units. This proves the first
inequality. Since $x\le2$, its right side is at most
$3n-\max\{h,4k-h\}\le3n-2k$.

If $u=2k-h>0$, then $hx\le(h-k)(x+2)$ gives
$x\le 2-2u/k$. Substituting in
$T\le(n-h)(x+1)+(h-k)(x+2)$ gives the sharper bound.
\end{proof}

\noindent
In particular $T>3n-2s-2$ forces $k\le s$. At $T=3n-2s$ a saving
of $s$ by one agent forces $h=2s$, all $2s$ small masses equal to
$2\eps$ and all remaining masses equal to $3\eps$.

\paragraph{Why a third small piece is insufficient.}
Consider a putative saving of two queries by one agent, with only
three pieces in $H$. At every vertex at least two of the three
disappear. The remaining one carries at most $z_i+\eps$. Averaging
over vertices would give $3p_1\le p(H)\le p_i+\eps\le p_1+2\eps$,
contrary to $p_1>\eps$. The proof above quantifies this obstruction
when more than two queries are saved.

\newpage
\section{Counting the savings across agents}
\begin{proof}[Proof of Theorem~\ref{th:first}]
It remains to bound the total saving for $t_s\le\eps<t_{s+1}$
and to construct matching protocols. Write $g(a)=a(n-2a)$.
The range $13s\le3n+5$ implies $n\ge4s-1$. Thus $g$ is strictly
increasing on the integers from $0$ to $s$. Assume some agent saves
a query, since otherwise the bound is immediate. If $k=1$, the two
smallest holders cannot save, so the saving is at most $g(1)$.

Suppose $k\ge2$. We claim $x>3/2$. Otherwise Lemma~\ref{lem:savings}
gives
\[
 T\le \tfrac52 n+\min\{-h/2,h-7k/2\}\le\tfrac52n-\tfrac52 .
\]
Use the first term for $h\ge5$ and the second for $h\le4$.
But $T>3n-2s-2\ge\tfrac52n-\tfrac52$. This proves the claim.
Now no holder in $H$ can save, since
$p_1+p_2>3\eps\ge p_i+\eps$ for every $i\in H$.

Thus at most $k(n-h)$ queries are saved. If $h\ge2k$ this is at
most $g(k)\le g(s)$. Otherwise put $u=2k-h$ and $a=s-k$.
The sharper bound of Lemma~\ref{lem:savings} gives
\[
 6u\le (2n-k)u/k< 2(a+1),
\]
where $n\ge4s-1$ and $k\ge2$ give the first inequality. Hence
$3u\le a$ by integrality. Since $13s\le3n+5$ and $a\ge1$,
\[
 g(s)-g(k)=a(n-4s+2a)\ge a(s+1)/3>ku.
\]
This gives the requisite bound even when $h<2k$.

For $\eps<t_1$, one holder makes $n-1$ prefix cuts to create
consecutive equal shares. Each other holder evaluates all but the
last share, inferring the last value by normalization. For
$t_s\le\eps<t_{s+1}$ a small holder makes the cuts for the list
\[
 \underbrace{2t_s,\ldots,2t_s}_{2s\ \mathrm{pieces}},\quad
 \underbrace{3t_s,\ldots,3t_s}_{n-2s\ \mathrm{pieces}} .
\]
Each other small holder checks the list in $n-1$ queries. Each large
holder checks the $s$ successive pairs of small pieces and the
$n-2s$ other pieces, inferring one block value. This saves $s$
queries per large holder. If all checks pass, a large holder values
her share at $3t_s$ and each rival at most $4t_s$. Small holders
know all values and face the same maximum gap $t_s$.

Throughout, cuts are from 0 at successive cumulative targets.
Strictly increasing targets give strictly ordered roots even on a
common valuation with flat portions. Common runs always pass. On a
failed check discard the proposal and restart on the full cake with
a bounded exact protocol \cite{aziz}. For a guarantee explicitly
covering every legal cut reply see \cite[Theorem~1.1]{tight}.
\end{proof}

\newpage
\section{Equal shares and larger tolerances}\label{sec:equal}
What changes if every common run must give all holders the same
common value? Let $E_n(\eps)$ denote the cost with this requirement.

\begin{theorem}
For $n\ge3$, $E_n(\eps)=n(n-1)$ for $0\le\eps<1/n$, while
\[
 E_n(1/n)=n\lceil(n-1)/2\rceil.
\]
\end{theorem}
\begin{proof}
Below $1/n$, (1) forces $m_i\ge n-1$ for every agent. Equal prefix
cuts and checks attain the bound. At $1/n$, take a vertex minimizing
$z_i$ in $P_i$. Since $p\in P_i$, $z_i\le1/n$. If $z_i>0$, at most
$m_i$ rivals carry mass, each at most $2/n$. Hence $1\le(1+2m_i)/n$.
If $z_i=0$, at most $m_i+1$ rivals carry mass, each at most $1/n$.

For the matching construction number the consecutive pieces from 1.
Each odd holder supplies the internal boundaries adjacent to her
piece by prefix cuts, with target $j/n$ at boundary $j$. Each
internal boundary is requested exactly once. Restart on disordered
cuts or any failed check, as before.

Each odd holder knows her own value $1/n$ and the totals to her
left and right. On each side separately group the rivals in pairs
with at most one singleton. Check that block values match their
sizes divided by $n$, inferring one block per nonempty side. Each
inference pays for one cut. Since the left side has even size,
the cost is $\lceil(n-1)/2\rceil$.

Each even holder groups the other pieces in cyclic order in pairs
with at most one singleton. Check these blocks and her own piece,
inferring one value. A wrapping block takes one evaluation of its
complement. Thus the same count applies. On acceptance every holder
knows her own value and a cap of $2/n$ for each rival. Common runs
always pass.
\end{proof}

\paragraph{The full range up to constants.}
For $n\ge2$ and $0\le\eps<1$,
\[
 \max\left\{n,\frac{n^2}{1+n\eps}-n\right\}
 \le \cost \le n-1+(n-1)
 \left\lceil\frac{n-1}{\lfloor1+n\eps\rfloor}\right\rceil .
\]
Use one cutter for equal shares and cyclic groups of size at most
$\lfloor1+n\eps\rfloor$ for the other holders. Conversely a vertex
minimizing $z_i$ in $P_i$ has at most $m_i+1$ positive entries, each
at most $p_i+\eps$. Sum $m_i+1\ge1/(p_i+\eps)$ and use convexity.
No piece has common mass one, so an unqueried holder could concentrate
her measure on a positive rival piece. Thus $m_i\ge1$.
These bounds give $\cost=\Theta(n^2/(1+n\eps))$ uniformly, using
$\lfloor1+n\eps\rfloor\ge(1+n\eps)/2$. At $\eps\ge1$ the unrestricted
cost is zero.

\newpage
\section{Fixed tolerances and the three-agent curve}\label{sec:larger}
For a fixed tolerance $0<\eps<1$ the leading constant in the cost
counts the minimum number of cuts needed to divide
the cake into blocks of value at most $\eps$.

\begin{theorem}\label{th:fixed}
For an integer $1\le k<n$ and $1/(k+1)\le\eps<1/k$,
\[
                 nk-k^2<\cost\le nk .
\]
In particular, for fixed $0<\eps<1$ the ratio $\cost/n$ tends to
$\lceil1/\eps\rceil-1$.
\end{theorem}
\begin{proof}
One holder makes $k$ prefix cuts for $k+1$ equal blocks. Each
other holder checks all but one block, with the usual restart on
disagreement. Subdivide the blocks arbitrarily into $n$ consecutive
pieces in total, one per holder. Each rival receives a subset of a
block, worth at most $1/(k+1)$ to any holder who passed the checks.

Suppose $m_i<k$. At a vertex minimizing $z_i$ in $P_i$, we must
have $z_i>0$. Otherwise at most $k$ positive entries, each at most
$\eps<1/k$, would sum to one. Thus there are at most $m_i$ positive
rival entries, so
\[
 1\le (m_i+1)z_i+m_i\eps,\qquad
 p_i\ge z_i\ge\frac{1-m_i\eps}{m_i+1}>
             \frac{k-m_i}{k^2}.
\]
The strict inequality uses $m_i\ge1$. Summing over holders with
$m_i<k$ gives a total saving of less than $k^2$ against $nk$.
\end{proof}

\paragraph{One query per holder.}
For $n\ge4$, the first tolerance allowing cost $n$ is $1/2$.
Indeed, when $\eps<1/2$ the same vertex argument with $m_i=1$
gives $p_i\ge(1-\eps)/2>1/4$, impossible for every holder at once.
For $1/2\le\eps<1$ use Theorem~\ref{th:fixed} with $k=1$.

\paragraph{Three agents.}
The complete answer is
\begin{center}\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
Tolerance & $[0,1/7)$ & $[1/7,1/5)$ & $[1/5,1/3)$ & $[1/3,1)$ & $[1,\infty)$\\
\midrule
$Q_3(\eps)$ & 6 & 5 & 4 & 3 & 0\\
\bottomrule
\end{tabular*}
\end{center}
For $\eps<1/3$, if $q\ge1$ agents get one query each, their shares
are at least $(1-\eps)/2$ by the two-coordinate bound. The others
get at least $(1-3\eps)/2$ by envy. Hence
$2\ge q(1-\eps)+(3-q)(1-3\eps)$, giving $\eps\ge1/(9-2q)$.
Costs at most $5,4,3$ force $q\ge1,2,3$, respectively.
Theorem~\ref{th:first} supplies the first two upper bounds. At $1/5$, one
holder cuts the list $(1/5,2/5,2/5)$ and takes the first share.
Each other holder checks only her own $2/5$, leaving at most $3/5$
for either rival. Restart on failure. From $1/3$ up to $1$, use
the equal-share protocol of Section~\ref{sec:equal} and the lower
bound of one query per agent.

\newpage
\section{Certifying a prescribed division}
Fix a partition into finite unions of intervals with each owner
receiving length $1/n$. A certificate for agent $i$ consists of
interval values on the uniform input that guarantee her envy bound
for every nonatomic valuation giving those values. This is precisely
what her part of any successful uniform transcript must do.
Conversely one may evaluate the intervals, accept the prescribed
allocation on agreement and otherwise restart. This section counts
interval queries only.

Ignore endpoint assignments. Read the owners of the positive-length
open cells between distinct breakpoints and merge equal neighbors,
including across the seam $0=1$. Add both lengths for a merged seam
run. Each of the $r$ changes of one-sided owner from $u$ to $v$
gives an arc $u\to v$ of a multigraph $G$. The cyclic word gives
an Euler tour. Write $c(G)$ for the largest number of directed simple
cycles in a partition of the indexed arcs.

\begin{theorem}\label{th:word}
The minimum exact certificate size for each agent is $r-c(G)$.
The minimum total is $n(r-c(G))$. Optimal queries may use just the
changes of owner as endpoints.
\end{theorem}

\begin{proof}
Let $V$ be the span of the constant function and the queried interval
indicators, modulo length-zero sets. For every $j$ put
$f_j=\ind_{A_j}-\ind_{A_i}$. If $f_j\notin V$, its residual $g$
after orthogonal projection onto $V$ in $L^2$ is a bounded step
function. The probability density $1+\delta g$ for small $\delta>0$
preserves all replies and gives envy $\delta\|g\|_2^2>0$.
Thus $V$ contains all $f_j$ and hence all piece indicators, since
$\sum_j f_j=1-n\ind_{A_i}$. Conversely this containment certifies
the tie. All functions here are step functions, so equality almost
everywhere can lose only finitely many endpoints.

Record jumps on the circle at every change of owner and query
endpoint. The kernel consists of constants. In a graph on these
positions, including isolated changes, give each query an undirected
edge joining its two endpoints. Its jumps are a difference of two
coordinate vectors, zero for a loop. Within each connected
component the edge differences span exactly the vectors of sum zero,
by summing along paths. An owner change $u\to v$ contributes the
vector $e_v-e_u$ across the piece indicators. Thus containment is equivalent to
each component collecting arcs of $G$ with equal indegree and
outdegree at each owner.

Each nonempty balanced set decomposes into cycles by repeatedly
removing a directed cycle. Hence at most $c(G)$ components contain
changes. Connecting $s$ changes costs at least $s-1$ queries even
with extra endpoints. This gives the lower bound. Conversely, for
each cycle in a maximum decomposition join its change positions
by a tree, querying the interval between the two positions on each
edge. The component criterion proves sufficiency.
\end{proof}

\noindent
Both words below have six changes and two runs per owner. Number
the changes from 1 to 6, starting just after the first symbol.
A pair $ab$ denotes the interval joining changes $a$ and $b$.
\begin{center}\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Owner order & Changes grouped by cycle & Queries per agent\\
\midrule
$1\,2\,3\,1\,2\,3$ & $(1,2,3)\ (4,5,6)$ & $12,\ 23,\ 45,\ 56$\\
$1\,2\,3\,1\,3\,2$ & $(1,6)\ (2,5)\ (3,4)$ & $16,\ 25,\ 34$\\
\bottomrule
\end{tabular*}
\end{center}

\newpage
\section{Small errors and arbitrary endpoints}
Let $d$ be the length of the shortest cyclic run. Query endpoints can
be arbitrarily close to changes of owner, so simply snapping each
endpoint to a nearby change could invalidate a certificate.

\begin{proposition}\label{prop:round}
If $0\le(n-1)\eps<d$, Theorem~\ref{th:word} still gives the minimum
for additive $\eps$-certificates of the prescribed division.
\end{proposition}
\begin{proof}
Subdivide the line at all distinct breakpoints and query endpoints,
keeping only positive-length cells. Let $x$ be
the vector of cell lengths, $M$ the matrix of queried indicators on
the cells with a row of ones included, and $f_j$ the vector from
the preceding proof. Any $z\ge0$ with $Mz=Mx$ can be realized
by a density constant on each cell. This set of $z$ contains $x$ and
is compact by normalization. For each $j\ne i$, linear programming
duality with unrestricted multipliers gives
\[
 \eps\ \ge\ \max_{z\ge0,\ Mz=Mx} f_j^\top z
       = \min_{M^\top y\ge f_j} x^\top M^\top y .
\]
The minimum has an integral solution. Indeed, each row of $M$
has consecutive ones. In any square submatrix subtract each previous
column from its successor, working from right to left. Each row now
has at most one $1$ and one $-1$, so the determinant is $0$ or
$\pm1$. Expand inductively on a row with at most one entry, or
use zero row sums if every row has two. Keeping a basis of the rows
of $M$ preserves the possible majorants $M^\top y$ and the objective.
The reduced dual has no lines, so an optimal vertex exists. Its active
constraints have integer right sides from $f_j$, hence Cramer's rule
gives integrality even for irrational cell lengths.

Choose such an optimum $y^{(j)}$ for each rival. The slack
$M^\top y^{(j)}-f_j$ is nonnegative and integer-valued with integral
at most $\eps$, since $x^\top f_j=0$. It is at least one on any
cell where it is positive. The union of these exceptional cells
over all rivals has length at most $(n-1)\eps<d$.
Choose one interior point of each cyclic run outside this union
and away from endpoints. On those points all differences belong
to the restricted row span. In cyclic order each query selects a
consecutive block, possibly empty or full. Extend the selected
block to the corresponding whole runs, dropping constant rows and
using a complement and the constant if a block wraps around 0.
The same identities now hold on entire runs away from endpoints.
Thus we have an exact certificate at no greater cost.
\end{proof}

\paragraph{Why the interval restriction matters.}
For $123123$, the two whole-owner indicators for owners 1 and 2
would certify all three masses in two integral queries. Intervals
require four, even with the small errors above.

There is still a restriction on any exact common run. The constant and the functions
recorded for $i$ must span every piece indicator in $L^2(\mu)$.
The bounded projection residual argument of Theorem~\ref{th:word}
applies with density relative to $\mu$. At $m_i=n-1$ the span is
exactly the $n$-dimensional space of functions constant on each
piece. In particular every queried interval is a union of whole
pieces modulo $\mu$-null sets, with value a multiple of $1/n$.
This necessity alone need not control valuations singular to $\mu$.

\newpage
\section{Computing the cost}
Let $n$ vary. Encode an explicit ordered list of rational breakpoints
and owner labels in binary, with total length $1/n$ for each owner.
The input includes a designated agent and a nonnegative integer $K$.

\begin{proposition}
Deciding whether the agent has an exact certificate of at most $K$
interval queries is NP-complete. The same holds at the positive
tolerance $\eps=d/(2n)$ computed from the input.
\end{proposition}
\begin{proof}
A witness partitions the indexed arcs into at least $r-K$ simple
directed cycles. Adjacency, simplicity and exact coverage can all be
checked in polynomial time, as can the lengths and $d$ by rational
arithmetic. Proposition~\ref{prop:round} transfers this criterion to
the stated tolerance.

For hardness start from a valid, explicitly given partial Latin
square \cite{colbourn}. Orient the complete
tripartite graph on rows, columns and symbols cyclically in that
order. For each filled entry remove its row--column--symbol triangle.
These triangles are arc-disjoint. The remainder is balanced and its
arcs partition into triangles exactly when the square can be completed.
Indeed each unfilled cell needs one symbol, and each unused row--symbol
or column--symbol pair must occur once.

Discard isolated vertices. If there is more than one weak component,
identify one chosen vertex from each component to a single vertex.
A simple cycle stays in one original component, since it cannot
visit the common vertex twice. This preserves the triangle question
and creates a connected balanced graph with no cycles of length
less than three. A full square maps to consecutive thirds with $K=2$.
Otherwise $b$ blanks give $r=3b$ arcs, so $c(G)\le r/3$ with equality
precisely in the yes case.

Read an Euler tour as a cyclic word of arc tails. For the resulting
$n$ vertices give each occurrence of $v$ length
$1/(n\deg^+(v))$. Consecutive tails differ even across the seam.
Each $v$ occurs $\deg^+(v)$ times, so its total length is $1/n$.
The product of the $r$ denominators has $O(r\log(nr))$ bits. Thus
the prefix sums have polynomial bit length. Set $K=2r/3$ and apply
Theorem~\ref{th:word} and Proposition~\ref{prop:round}.
\end{proof}

\paragraph{Fixed number of owners.}
For fixed $n$, tabulate the optimum by the multiplicities remaining
on the $n(n-1)$ ordered pairs. Start with zero on the empty graph.
At each nonempty balanced state remove one available simple cycle,
maximizing one plus the smaller optimum over the finitely many
cycle types. There are at most $(r+1)^{n(n-1)}$ states, polynomial
in the explicit input size for fixed $n$.

\paragraph{Interchange distance.}
The mismatch arcs of the owner word and its one-place rotation are
precisely the arcs of $G$. Thus $r-c(G)$ is also the minimum number
of arbitrary swaps taking one word to the other \cite{amir}.
Bonnet, Miltzow and Rz\k{a}\.zewski \cite[Section~7.2]{bonnet} prove
hardness of directed triangle decomposition on Eulerian digraphs
without digons and use the same $2r/3$ threshold for colored token
swapping. The cake application rests on the interval equivalence,
the equal-length realization and the transfer to positive error.

\newpage

\section{Scope and earlier bounds}
\paragraph{Choosing a root.}
All common-profile bounds here still hold if the oracle must always
return the leftmost root, or always the rightmost. In the lower
bounds every altered measure $\nu$ is absolutely continuous with
respect to the original $\mu$. For $0<\eta<1$ use
$(1-\eta)\nu+\eta\mu$ instead. This preserves the same equations
and exactly the null intervals of $\mu$, hence the entire set of
roots around each recorded endpoint. Letting $\eta$ decrease to
zero gives each required envy inequality. The same argument applies
to the cell masses in Proposition~\ref{prop:round}. The constructions
already tolerate all roots.

\paragraph{Earlier bounds.}
Procaccia \cite[Lemmas~3.3--3.5]{proc} perturbs values inside gaps
between queried points. Coacci \cite[Theorems~15, 21--22]{coacci}
obtains $n\max\{\lfloor n/2\rfloor,2\}$ on the uniform input with
interval queries for $n\ge3$. Coacci also gives the six-answer
certificate for thirds and notes that a uniform adversary cannot
improve the three-agent bound. The boundary test in
\cite[Lemma~4.2]{tight} gives $n(n-1)$ directly for prefix queries
with finite-interval outputs, since one query exposes one point.
The cubic worst-case lower bound there uses heterogeneous profiles.

Farhadi and Hajiaghayi \cite[Theorem~2.3]{random} give a quadratic
lower bound on the expected cost on uniform input for exact
randomized protocols with fixed positive success probability. At
probability one their stated bound is $n(n-1)/2$ for $n\ge3$.
Replay here uses correctness on every run and therefore does not
automatically cover exceptional random tapes.

The argument on uniform input depends on counting individual
answers. One interval can have two useful endpoints but gives only
one equation. Even at positive tolerance, a saving before $1/n$
requires unequal treatment of identical valuations on that run.
Theorem~\ref{th:first} gives the first such tolerance and subsequent
costs for a range of $s$. We do not claim that the restriction
$13s\le3n+5$ is sharp. The full sequence of optimal common costs for general $n$
and the exact three-agent worst case on heterogeneous profiles
remain unresolved here.


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{3pt}
\bibitem{amir} A. Amir, T. Hartman, O. Kapah, A. Levy and E. Porat.
\href{https://doi.org/10.1137/080712969}{On the cost of interchange rearrangement in strings}.
\emph{SIAM J. Comput.} 39 (2009).
\bibitem{aziz} H. Aziz and S. Mackenzie.
\href{https://arxiv.org/abs/1604.03655}{A discrete and bounded envy-free cake cutting protocol for any number of agents}.
FOCS, 2016.
\bibitem{bonnet} \'E. Bonnet, T. Miltzow and P. Rz\k{a}\.zewski.
\href{https://doi.org/10.1007/s00453-017-0387-0}{Complexity of token swapping and its variants}.
\emph{Algorithmica} 80 (2018), 2656--2682.
\bibitem{coacci} L. Coacci.
\href{https://hexagonmath.org/pdf/2612.02773v1}{Three agents need six queries.
A machine-checked lower bound for envy-free cake cutting}.
Hexagon 2612.02773v1, 2026.
\bibitem{colbourn} C. J. Colbourn.
\href{https://doi.org/10.1016/0166-218X(84)90075-1}{The complexity of completing partial Latin squares}.
\emph{Discrete Appl. Math.} 8 (1984), 25--30.
\bibitem{random} A. Farhadi and M. Hajiaghayi.
\href{https://arxiv.org/abs/2611.11424v2}{The query complexity of envy-free division.
Cake, chores, and mixed resources}. arXiv:2611.11424v2, 2026.
\bibitem{proc} A. D. Procaccia.
\href{https://www.ijcai.org/Proceedings/09/Papers/049.pdf}{Thou shalt covet thy neighbor's cake}.
IJCAI, 2009.
\bibitem{tight}
H.~Aziz, S.~Br\^anzei, A.~Farhadi, M.~Hajiaghayi, S.~Mackenzie,
A.~D.~Procaccia, A.~Psomas, P.~Ramakrishnan, N.~Shah, M.~Suzuki
and Q.~Ye (contributors).
\href{https://hexagonmath.org/pdf/2612.00180v3}{Tight deterministic bounds for exact envy-free cake cutting}.
Hexagon 2612.00180v3, 2026.
\end{thebibliography}
\endgroup
\end{document}